\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Dren}{D_{\alpha}}
\title{Exact R\'enyi Divergence of the Gaussian Mechanism in Lean 4:\\
Scalar, Diagonal, and Correlated Covariance}
\author{Ryan Williams\\
Sovereign Mohawk Proto LLC, Seattle, Washington, USA\\
ORCID: 0009-0005-1126-7004\\
Email: \texttt{r.williamspbg@gmail.com}\\
GitHub: \texttt{rwilliamspbg-ops}}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
The Gaussian mechanism is the workhorse of differential privacy, and its
R\'enyi differential privacy (RDP) analysis rests on one exact computation:
the R\'enyi divergence between two equal-variance Gaussians. We report a
Lean~4 formalization of that computation at three levels of generality.
For scalar Gaussians with means differing by $\Delta$ and common standard
deviation $\sigma\ne0$, the divergence of order $\alpha\ne1$ is exactly
$\alpha\Delta^2/(2\sigma^2)$; the bound is attained, the sensitivity
hypothesis is load-bearing, and a calibration corollary gives the noise
scale sufficient for a target RDP budget. For diagonal covariance the
divergence is the sum of the coordinate terms. For arbitrary
positive-definite covariance $S$ and mean shift $\mu$, the divergence is
exactly $\frac{\alpha}{2}\,\mu^{\top}S^{-1}\mu$, proved with no supplied
square-root factor: the proof instantiates at the continuous functional
calculus square root $\sqrt{S}$. Composition over product measures adds
divergences, with a machine-checked witness that the positivity hypotheses
cannot be dropped, and two independent rounds double the scalar bound.
The order-$\alpha=1$ case is pinned separately: the divergence definition
returns $0$ there, the unconditional closed form is refuted for
$\mu\ne0$, and the correct statement is the punctured limit
$\alpha\to1$. These are exact results about a density model. We claim no
rigorous $(\varepsilon,\delta)$ accountant for any deployed system, and
the runtime differential privacy of the surrounding federated-learning
prototype remains approximate.
\end{abstract}

\medskip
\noindent\textbf{Artifacts.} Lean sources are included in the \texttt{anc/}
directory of the submission archive and are available in the public
repository at commit \texttt{f82edc86a26ccbbb77a1bfb029ad7ea514854934}
\cite{smp-repo}. Companion notes treat a Multi-Krum composition
counterexample \cite{hexagon1} and a vacuous Groth16 soundness assumption
\cite{hexagon2}; no prior version of this note has been published.

\section{Introduction and a convention that must not be silent}

R\'enyi differential privacy \cite{mironov2017} measures privacy loss by
the R\'enyi divergence \cite{renyi1961} between the output distributions
on adjacent inputs. For the Gaussian mechanism the analysis is a
completed square, but formalizing it measure-theoretically --- densities,
real powers, product measures, matrix square roots --- is where the work
is. This note records that formalization in Lean~4 with Mathlib
\cite{lean4,mathlib}, in the context of a federated-learning prototype
whose aggregation and claim-boundary discipline are described elsewhere
\cite{smp-repo,hexagon1,hexagon2}.

\paragraph{Orientation convention.}
The library definition is
\[
\texttt{RenyiDivergenceMeasure}\ p\ q\ \alpha\ \mu
\;=\;\frac{1}{\alpha-1}\log\int \frac{q(x)^{\alpha}}{p(x)^{\alpha-1}}\,d\mu(x).
\]
In standard notation, where
$\Dren(P\|Q)=\frac1{\alpha-1}\log\int p^{\alpha}q^{1-\alpha}$, this is
$\Dren(q\|p)$: \emph{the arguments of the Lean definition are reversed
relative to the standard convention}. Throughout this note we write
$\Dren(\mathcal N(\mu,S)\|\mathcal N(0,S))$ for
\texttt{RenyiDivergenceMeasure} applied to the centred density first and
the shifted density second. For equal-covariance mean shifts the value is
symmetric in the two arguments, so every headline number below is
unaffected; we state the convention explicitly because silently swapping
arguments is exactly the kind of defect this project has been bitten by
before \cite{hexagon2}. We do not rename the definition for this
submission; the disclosure is the fix at the exposition level.

\paragraph{What is and is not claimed.}
Exact divergence of an explicit density model, with hypotheses stated.
Not claimed: a rigorous $(\varepsilon,\delta)$ accountant, correctness
of any runtime noise generation, or exact differential privacy of the
deployed prototype, whose runtime DP is approximate. The sensitivity of
a query is an explicit hypothesis, owned by whoever integrates the
mechanism with a clipping and aggregation rule.

\section{Scalar case and the mechanism guarantee}

Write $\mathcal N(m,\sigma^2)$ for the Gaussian density of mean $m$ and
standard deviation $\sigma$ (\texttt{gaussianDensity}).

\begin{theorem}[\texttt{gaussianRDPBound\_measure},
\texttt{gaussianRDPBound\_measure\_general}]
For $\sigma\ne0$ and $\alpha\ne1$,
$\Dren(\mathcal N(\Delta,\sigma^2)\|\mathcal N(0,\sigma^2))
=\alpha\Delta^2/(2\sigma^2)$, and more generally the divergence between
$\mathcal N(m_1,\sigma^2)$ and $\mathcal N(m_2,\sigma^2)$ is
$\alpha(m_2-m_1)^2/(2\sigma^2)$.
\end{theorem}

The proof evaluates the R\'enyi integral by completing the square
(\texttt{gaussianRDP\_integral}) and simplifying
$\frac1{\alpha-1}\log\exp(\alpha(\alpha-1)\Delta^2/(2\sigma^2))$. This
supersedes an earlier existence witness
(\texttt{Theorem2RDP.gaussianRDPBound}, now quarantined) which exhibited
the value without deriving it; we cite that witness as history only,
never as a result.

\begin{theorem}[\texttt{gaussianMechanism\_rdp},
\texttt{gaussianMechanism\_calibrated}]
Let $q$ be a real-valued query, $\sigma\ne0$, $\alpha\ne1$,
$0\le\alpha$, and suppose adjacent inputs satisfy
$|q(x)-q(x')|\le\Delta$. Then the divergence between the release
densities $\mathcal N(q(x),\sigma^2)$ and $\mathcal N(q(x'),\sigma^2)$
is at most $\alpha\Delta^2/(2\sigma^2)$. If moreover
$\alpha\Delta^2\le2\varepsilon\sigma^2$, it is at most $\varepsilon$:
the scale $\sigma^2\ge\alpha\Delta^2/(2\varepsilon)$ suffices.
\end{theorem}

Two pins keep the statement honest. The bound is attained
(\texttt{gaussianMechanism\_rdp\_attained}: $\Delta=\sigma=1$,
$\alpha=2$, divergence exactly $1$), so it is not merely an upper
estimate. And sensitivity is load-bearing
(\texttt{gaussianMechanism\_sensitivity\_load\_bearing}): inputs two
apart with the bound claimed for $\Delta=1$ violate it, a machine-checked
witness that the hypothesis $|q(x)-q(x')|\le\Delta$ cannot be dropped.

\section{Diagonal covariance}

\begin{theorem}[\texttt{gaussianRDPMeasure\_diagonal}]
For coordinate scales $\sigma_i\ne0$ and shifts $\Delta_i$, $\alpha\ne1$,
the divergence between the product densities
$\prod_i\mathcal N(\Delta_i,\sigma_i^2)$ and
$\prod_i\mathcal N(0,\sigma_i^2)$ on $\mathbb R^{\iota}$ is
$\sum_i \alpha\Delta_i^2/(2\sigma_i^2)$.
\end{theorem}

The integrand splits as a product of coordinate integrands (real powers
of products of non-negative densities), Fubini over the finite product
volume factorizes the integral, and each factor is the scalar integral.
The hypothesis $\sigma_i\ne0$ is not vacuous: at $\sigma=0$ the
``density'' is identically $0$ and integrates to $0$, not $1$
(\texttt{gaussianDensity\_zero\_sigma},
\texttt{integral\_gaussianDensity\_zero\_sigma}).

\section{Correlated covariance}

Let $S$ be a positive-definite real matrix and
$\mathcal N(\mu,S)$ the multivariate Gaussian density with mean $\mu$
and covariance $S$ (\texttt{mvGaussianDensityWithMean}), normalized:
it integrates to $1$ under positive definiteness alone
(\texttt{mvGaussianDensityWithMean\_integrates\_to\_one\_of\_posDef}).

\begin{theorem}[\texttt{gaussianRDPMeasure\_correlated\_of\_posDef}]
For $S$ positive definite, any $\mu$, and $\alpha\ne1$,
\[
\Dren(\mathcal N(\mu,S)\|\mathcal N(0,S))
=\frac{\alpha}{2}\,\mu^{\top}S^{-1}\mu.
\]
\end{theorem}

The proof first establishes the formula under a factorization
$S=BB$ with $B$ Hermitian and $\det B\ne0$
(\texttt{gaussianRDPMeasure\_correlated\_of\_mul\_mul}), by an affine
change of variables reducing to the diagonal case, and then removes the
factorization hypothesis by instantiating $B:=\sqrt{S}$, the continuous
functional calculus square root, whose determinant is non-zero and which
satisfies $\sqrt{S}\sqrt{S}=S$ for positive-definite $S$. No square root
is supplied by the user of the theorem. The diagonal theorem is recovered
as a special case (\texttt{gaussianRDPMeasure\_diagonal\_recovered}).

\paragraph{The case $\alpha=1$ is definitional, not removable.}
At order $1$ the prefactor $1/(\alpha-1)$ is $1/0=0$ in Lean's total
division, so the defined divergence is $0$
(\texttt{gaussianRDPMeasure\_correlated\_of\_posDef\_alpha\_one}), while
$\frac12\mu^{\top}S^{-1}\mu>0$ for $\mu\ne0$; the unconditional closed
form is therefore refuted at $\alpha=1$
(\texttt{...\_alpha\_one\_refuted}). The correct statement is the
punctured limit: as $\alpha\to1$ with $\alpha\ne1$, the divergence tends
to $\frac12\mu^{\top}S^{-1}\mu$
(\texttt{...\_tendsto\_alpha\_one}). A pointwise KL statement at
$\alpha=1$ would require changing the definition to include a KL special
case; we do not claim a multivariate KL limit beyond this punctured
limit of the defined quantity.

\section{Composition}

\begin{theorem}[\texttt{renyiDivergenceMeasure\_prod},
\texttt{gaussianRDPMeasure\_two\_rounds}]
For non-negative densities on product measure spaces whose marginal
R\'enyi integrals are positive, the divergence of the product densities
is the sum of the marginal divergences. In particular two independent
rounds of the scalar Gaussian mechanism have divergence exactly
$2\cdot\alpha\Delta^2/(2\sigma^2)$.
\end{theorem}

The positivity hypotheses are load-bearing, with a machine-checked
counterexample on a one-point space where a marginal integral vanishes
and the claimed equality would read $0=\log 4$
(\texttt{renyiDivergenceMeasure\_prod\_positivity\_needed}). This is the
measure-theoretic lift of the finite-support product rule; on the
counting measure the two definitions agree
(\texttt{renyiDivergenceMeasure\_count}).

\section{Methodology, provenance, and limits}

Theorem statements were verified against the Lean sources at commit
\texttt{f82edc86}; the cited modules
(\texttt{RenyiDivergenceMeasure}, \texttt{GaussianMechanism},
\texttt{RenyiDivergenceMultivariate},
\texttt{RenyiDivergenceMultivariateCovariance},
\texttt{RenyiDivergenceCompose}) contain no \texttt{sorry} or
\texttt{admit}. Compilation is by the repository CI; it was not
independently re-run for this packet. This work was developed by the
author with AI assistance for code review, claim checking, and manuscript
preparation; the author understands the statements, proofs, and
limitations claimed and takes responsibility for the submission.

Limits, plainly: (i) exact divergence of a density model, not a proof
about runtime noise, floating-point sampling, or any deployed accountant;
runtime DP in the prototype is approximate and no rigorous
$(\varepsilon,\delta)$ conversion is claimed here; (ii) sensitivity is a
hypothesis, and its correctness against a concrete clipping/aggregation
rule is the integrator's obligation; (iii) the argument-order convention
of \S1 is reversed relative to standard notation and is disclosed, not
renamed; (iv) $\alpha=1$ is excluded from every closed form, for the
definitional reason pinned above; (v) composition is proved for product
measures with positive marginal integrals, not for adaptive composition
in general.

\end{document}